\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=27mm,bottom=27mm,left=26mm,right=26mm,headheight=15pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,xcolor,tikz,caption,fancyhdr}
\usepackage[bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{
  hidelinks,allcolors=black,allbordercolors={0 0 0},pdfhighlight=/N,
  pdftitle={Counting Inversions on the Word RAM via Block Transposition},
  pdfauthor={Mingxuan Yin},
  pdfsubject={Exact deterministic inversion counting and planar dominance counting},
  pdfkeywords={word RAM, inversion counting, stable partition, matrix transposition}}
\setlist[enumerate]{leftmargin=2.0em,itemsep=0.22em,topsep=0.4em,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Inv}{Inv}

\newcommand{\TT}{\mathcal T}
\newcommand{\MM}{\mathcal M}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\topic}[1]{\par\addvspace{.55em}\noindent\textbf{#1}\quad}
\title{\bfseries Counting Inversions on the Word RAM\\[.15em]via Block Transposition}
\author{Mingxuan Yin\\[.25em]
  \normalsize Southern University of Science and Technology (SUSTech)\\[.05em]
  \normalsize\href{mailto:yinmx2024@mail.sustech.edu.cn}{\texttt{yinmx2024@mail.sustech.edu.cn}}}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We give a deterministic algorithm for counting inversions in a sequence
of $n$ word-sized integers on a word RAM with $\Theta(\log n)$-bit words.
Its worst-case running time, including preprocessing, is at most
$n\sqrt{\log n}\,(\log\log n)^{-1/4+o(1)}$, and it uses $O(n)$ words
of space. The algorithm processes several bits of each key in a single
stable partition. The current digits of a batch fit in one word, even
though the records occupy many words. A table indexed by the digits
specifies three rounds of permutations within words. Two fixed block
transpositions between these rounds suffice to realize the partition.
We implement the transpositions by simulating a fixed multitape Turing
machine. The time bound follows from the transposition reduction of
Harvey and van der Hoeven and the uniform multiplication bound stated
in a preprint by OpenAI. The same bounds hold for counting bichromatic
dominance pairs in the plane.
\end{abstract}

\section{Introduction}\label{sec:intro}
For an integer sequence $A=(a_0,\ldots,a_{n-1})$, define
\[
  \Inv(A)=\card{\{(i,j):0\le i<j<n,\ a_i>a_j\}}.
\]
Chan and P\u{a}tra\c{s}cu~\cite[Section~2.1]{CP} compute this quantity
in $O(n\sqrt{\log n})$ time. Their algorithm divides the bits of a rank
into groups. It spends linear time per group to assemble short records,
then processes one bit at a time by stable binary partition on packed
words. Each partition moves the entire short record. We ask how many
bits of the key can be processed in a single pass over the packed words.

\begin{theorem}\label{thm:main}
There is a single deterministic word-RAM algorithm that computes
$\Inv(A)$ exactly for every sequence of $n$ one-word integers, including
sequences with repeated keys. For word length $w=\Theta(\log n)$, it
uses $O(n)$ words of space. For every fixed $\eta>0$, its worst-case
running time, including the construction of all tables, satisfies
\begin{equation}\label{eq:strong}
  T(n)=O_\eta\!\left(
    \frac{n\sqrt{\log n}}{(\log\log n)^{1/4-\eta}}
  \right).
\end{equation}
In particular, $T(n)=o(n\sqrt{\log n})$.
\end{theorem}

The parameter $\eta$ enters only the analysis. The program, the digit
width for a given $n$, and all tables are independent of $\eta$.
The saving is a power of $\log\log n$. Equation~\eqref{eq:strong}
does not imply $O(n(\log n)^{1/2-\varepsilon})$ time for any fixed
$\varepsilon>0$.

\newpage
\topic{The role of transposition.}
Suppose one logical word contains $B$ records. A table can separate
the records with digit zero from those with digit one in constant time.
With $s$ possible digits, writing up to $s$ separate fragments per word
can cost more than the binary partitions it replaces. We group
$s$ words into one batch and partition their contents together.
Each digit value then occupies a single interval in the batch. All $s$
intervals together can be appended to the output streams in $O(s)$ time.

The difficulty is to produce these intervals. We take $B=s^2$ and view
the batch as an $s\times s$ matrix of blocks, each consisting of $s$
records. The digit string is short enough to tabulate the entire routing
decision. A matching argument turns this decision into three local
permutations separated by two transpositions of the same shape.
If one transposition takes $O(sF)$ time, the cost per digit per logical
word is $O(F)$. Processing $h=\log s$ bits at a time gives a saving
whenever $F=o(h)$.

\topic{From multiplication to partitioning.}
For our parameters a batch occupies $\Theta(s\log n)$ bits. We tabulate
the effect of $\Theta(\log n)$ consecutive transitions of a fixed
multitape Turing machine. Each entry can then be applied in constant
time on the word RAM. To obtain a single transposition machine for all
input lengths, we combine the multiplication bound of
OpenAI~\cite[Theorem~1.1]{OAI} with the reduction of Harvey and van der
Hoeven~\cite[Corollary~6.2]{HV}. This gives
$F=O_\eta(h^{1/2+\eta})$ for every fixed $\eta>0$.
Section~\ref{sec:transfer} relates the counting time to $F$.
Section~\ref{sec:tapes} proves the simulation bound and shows why a
single choice of $h$ suffices for all $\eta$.

\section{Rank decomposition and packing}\label{sec:packing}
All logarithms are to base two. Write $[m]=\{0,\ldots,m-1\}$. We use constant-time
random access, comparisons, Boolean operations, shifts, addition, subtraction,
and multiplication on words. The word length suffices to address the
linear workspace. The answer and all counts use $O(\log n)$ bits.
A constant number of half-word products and additions therefore suffice
for each multiply-add on counts. We construct every table from the input
length using a uniform program.

\subsection{Stable ranks}
For $n\ge 2$, let
\[
 K=\lfloor\log n\rfloor+1,\qquad H=\lfloor\log K\rfloor,\qquad N=2^K.
\]
Use stable radix sorting to rank the keys in $[n]$, breaking ties by
input position. Digits of $\lfloor\log n\rfloor$ bits require at most
$n$ buckets and $O(1)$ passes, so this costs $O(n)$ time and space.
For $i<j$, the rank of $a_i$ exceeds the rank
of $a_j$ exactly when $a_i>a_j$. Restore the ranks to input order and
append $n,n+1,\ldots,N-1$ in increasing order. The result
is a permutation $\pi$ of $[N]$ with $n<N\le 2n$ and
$\Inv(\pi)=\Inv(A)$. We use mergesort for bounded input lengths and
assume henceforth that $K$ is sufficiently large.

For a sequence $X$ of records and a key function $f$, let $\Inv_f(X)$
denote the inversion count of the sequence of keys. If
$f(x)=bq(x)+r(x)$ with $0\le r(x)<b$ and $X_i$ is the subsequence
with $q(x)=i$ in its original order, then
\begin{equation}\label{eq:split}
   \Inv_f(X)=\Inv_q(X)+\sum_i\Inv_r(X_i).
\end{equation}
Different quotients decide a comparison immediately. For equal quotients,
stability preserves the order of the pair and the remainders decide
the comparison.

\subsection{Choosing the digit and record widths}
We fix the digit width directly from the input length. Let
\begin{equation}\label{eq:balance}
   J=\lfloor\log H\rfloor,\qquad
   h=\left\lfloor\frac{2H-J}{8}\right\rfloor .
\end{equation}
This choice is computable by integer operations. For all sufficiently
large $K$, it satisfies $\lceil H/8\rceil\le h\le\lfloor H/4\rfloor$.
Set
\begin{equation}\label{eq:shape}
 s=2^h,\qquad B=s^2,\qquad M=s^3,\qquad
 t=\left\lfloor\frac{K}{64Bh}\right\rfloor,\qquad L=th .
\end{equation}
We call a group of $L$ consecutive bits a \emph{strip}. Each record holds
one strip, divided into $t$ digits of $h$ bits each. A \emph{logical word}
contains $B$ consecutive records and occupies part of one machine word.
A \emph{batch} contains $s$ logical words, hence $M$ records. Its bit
length is $V=ML$.

Since $2^H=\Theta(K)$ and $2^J=\Theta(H)$, the choice of $h$ gives
\begin{equation}\label{eq:width}
  h=\Theta(H),\qquad B=2^{2h}
  =\Theta\!\left(2^{H/2-J/4}\right)
  =\Theta\!\left(\frac{\sqrt K}{H^{1/4}}\right).
\end{equation}
In particular, $B\le\sqrt K$ and $K/(64Bh)\to\infty$.
The floor in~\eqref{eq:shape} therefore gives
\begin{equation}\label{eq:fit}
 \frac{K}{128}\le BL\le\frac{K}{64},\qquad
 Mh\le K^{3/4}H=o(K),\qquad V=\Theta(sK).
\end{equation}
The bound on $BL$ leaves room to index a table with an entire logical
word and a short instruction. The bound on $Mh$ lets us index another
table with one digit from every record in a batch.

\subsection{Ensuring full batches}\label{sec:full}
Write each rank as $x=Mq+r$ with $r\in[M]$. Since $M=2^{3h}$ divides
$N$, every quotient in $[N/M]$ occurs exactly $M$ times. Keep $\pi$
and make a second copy grouped stably by quotient using counting sort.
In each group concatenate the remainders in order. They occupy
$3Mh=o(K)$ bits. We tabulate their inversion count by enumerating
all strings of this length and testing all pairs in each string.
Construction costs $2^{3Mh}\poly(K)=o(n)$ time and space, and scanning
the groups costs $O(N)$ time. By~\eqref{eq:split}, only the inversion
count of the quotient sequence in input order remains.

Pad the $K-3h$ bits of a quotient on the left with zeros to a length
of $pL$ bits, where $p=\lceil(K-3h)/L\rceil$. Read strips and digits
from most to least significant. At each digit, a \emph{parent} is the
subsequence with a specified prefix of earlier digits. Every parent
consists of whole quotient classes, so its length is divisible by $M$.
Consequently every digit level contains exactly $N/M$ full batches.
This holds even at the deepest level, where a partial batch per parent
could otherwise dominate the running time.

\section{Stable partition of a batch}\label{sec:partition}
Index the positions of a batch by triples $(i,j,k)\in[s]^3$ in
lexicographic order. The first coordinate selects a logical word.
A permutation is \emph{local} if it preserves this coordinate.
Define
\[
     P(i,j,k)=(j,i,k).
\]
Thus $P$ transposes an $s\times s$ matrix in row-major order, preserving
the order of the bits within each entry of $sL$ bits.

\begin{lemma}[Routing by two transpositions]\label{lem:route}
For every permutation $\rho$ of $[s]^3$ there are local permutations
$U_1,U_2,U_3$ such that
\begin{equation}\label{eq:route}
  \rho=U_3\circ P\circ U_2\circ P\circ U_1 .
\end{equation}
\end{lemma}
\begin{proof}
Form a bipartite multigraph with a vertex for each source word on the
left and each destination word on the right. Each record contributes
one edge from its source to its destination, making the graph $B$-regular.
For every set $S$ of left vertices the $B\card{S}$ incident edges end
in its neighborhood $N(S)$, whose total degree is $B\card{N(S)}$.
Thus $\card{N(S)}\ge\card{S}$. Hall's theorem~\cite{Hall} gives a
perfect matching. Removing one perfect matching reduces every degree
by one, so iteration decomposes the edges into $s^2$ perfect matchings.
Index these matchings by $(u,v)\in[s]^2$.

Consider the edge in matching $(u,v)$ from $i$ to $j$ with source slot
$(a,b)$ and destination slot $(c,d)$. Route its record along
\[
 (i,a,b)\xrightarrow{U_1}(i,u,v)\xrightarrow{P}(u,i,v)
 \xrightarrow{U_2}(u,j,v)\xrightarrow{P}(j,u,v)\xrightarrow{U_3}(j,c,d).
\]
Each matching occurs once at every source and every destination, so
the first and last steps are local permutations. For fixed $(u,v)$,
the map $i\mapsto j$ is a bijection. The middle step is therefore
a permutation within word $u$.
\end{proof}

For a stable partition by digits $d_0,\ldots,d_{M-1}$, give record $i$
the rank of $(d_i,i)$ in lexicographic order as its destination.
This permutation depends only on the digit string. The records need
no extra fields for input positions.

\newcommand{\wordstage}[2]{%
  \begin{scope}[shift={(#1,0)}]
  \foreach \letter/\flag [count=\pos from 0] in {#2} {
    \pgfmathtruncatemacro{\xx}{mod(\pos,4)}
    \pgfmathtruncatemacro{\yy}{-floor(\pos/4)}
    \ifnum\flag=0\relax
      \fill[white] (\xx,1.18*\yy) rectangle ++(1,1);
      \node[text=black] at (\xx+.5,1.18*\yy+.5) {$\letter$};
    \else
      \fill[black!22] (\xx,1.18*\yy) rectangle ++(1,1);
      \node[text=black] at (\xx+.5,1.18*\yy+.5) {$\letter$};
    \fi
  }
  \foreach \yy in {0,-1.18} {
    \draw[black,line width=.38pt] (0,\yy) rectangle ++(4,1);
    \draw[black,line width=.38pt] (2,\yy) -- ++(0,1);
  }
  \end{scope}}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.442cm,y=.53cm,font=\small]
  \wordstage{0}{a/1,b/0,c/1,d/1,e/0,f/0,g/1,h/0}
  \wordstage{6.25}{b/0,a/1,c/1,d/1,g/1,e/0,f/0,h/0}
  \wordstage{12.5}{b/0,a/1,g/1,e/0,c/1,d/1,f/0,h/0}
  \wordstage{18.75}{b/0,e/0,g/1,a/1,f/0,h/0,c/1,d/1}
  \wordstage{25}{b/0,e/0,f/0,h/0,g/1,a/1,c/1,d/1}
  \wordstage{31.25}{b/0,e/0,f/0,h/0,a/1,c/1,d/1,g/1}
  \foreach \xx/\op in {0/U_1,6.25/P,12.5/U_2,18.75/P,25/U_3}
    \draw[->,black,semithick] (\xx+4.26,-.17) -- node[above=1pt,text=black]
      {$\op$} (\xx+5.99,-.17);
\end{tikzpicture}
\caption{A stable partition for $s=2$. Each row is a logical word
and the central line separates its two blocks. The digits in input order
are $1011\,0010$. Reading the final two rows gives $b,e,f,h$ for digit
zero followed by $a,c,d,g$ for digit one.}\label{fig:route}
\end{figure}

\subsection{Constructing the tables}\label{sec:tables}
\topic{Routing table.}
For each of the $2^{Mh}$ digit strings, store its inversion count, its
histogram, and three local permutations realizing~\eqref{eq:route} for
the stable partition. The map within one word takes $B\log B=2Bh$ bits
by listing destination slots. All three rounds use $6Mh$ bits.
The histogram and count take $O(sh)$ additional bits. By~\eqref{eq:fit}
the whole entry occupies $O(1)$ words.

Even exhaustive search suffices to construct this table. For each
string, enumerate at most $(B!)^{3s}\le 2^{6Mh}$ triples of local
permutations and test their action on the $M$ positions.
Lemma~\ref{lem:route} guarantees success. Testing a triple and computing
the count and histogram take $\poly(K)$ time. Thus the total time is
at most $2^{7Mh}\poly(K)=2^{o(K)}$.

\topic{Operations on a logical word.}
One table extracts the $B$ digits at a specified offset in a word.
Another applies a specified permutation to its $B$ records. Either
index needs at most
\[
  BL+2Bh+O(\log K)\le K/64+o(K)
\]
bits. The tables can again be constructed by enumeration, with
polynomial time in $K$ per entry. We concatenate the $s$ extracted
digit strings by shifts and Boolean operations in $O(s)$ time.
After looking up the routing plan, we extract each word's instruction
in constant time. All three rounds of local permutations together
take $O(s)$ time. Only the two applications of $P$ remain to be charged.

\subsection{Counting within and across batches}\label{sec:count}
Split a parent into consecutive batches $X_1,\ldots,X_m$. Let $D_j$
be the digit string of $X_j$, let $c_j(a)$ count occurrences of $a$
in $D_j$, and put $F_j(a)=\sum_{\ell<j}c_\ell(a)$. The number of
inversions at the current digit in this parent is
\begin{equation}\label{eq:cross}
   \sum_{j=1}^m\left(
     \Inv(D_j)+\sum_{a=0}^{s-1}c_j(a)\sum_{b=a+1}^{s-1}F_j(b)
   \right).
\end{equation}
The first term counts pairs within $X_j$. The second counts pairs
ending in $X_j$ and starting in an earlier batch. Scan $a$ downwards
and maintain the sum of earlier frequencies strictly above $a$.
Multiply by $c_j(a)$ before adding $F_j(a)$ to the sum. Updating the
histogram for the next batch brings the total to $O(s)$ time per batch.

For example, the batch in Figure~\ref{fig:route} contributes
$4+3+3+1=11$ internal inversions. If the next batch is $1100\,0100$,
it contributes $5+5+2=12$ more. The four ones of the first batch precede
the five zeros of the second, giving $4\cdot5=20$ cross-batch
inversions. The total at this digit is $43$.

\subsection{Writing the child sequences}\label{sec:output}
After the permutation, the records of digit $a$ form an interval whose
endpoints are determined by the histogram. Append each interval to
its own stream in batch order. A run of $r$ records spans at most
$2+\lfloor r/B\rfloor$ source words. Using shifts, masks, and a
partially filled last word, we append the run in $O(1+r/B)$ time.
Thus all appends from one batch take
\[
  O\!\left(\sum_{a=0}^{s-1}(1+c_j(a)/B)\right)
  =O(s+M/B)=O(s)
\]
time. To reserve contiguous output ranges we can first make one pass
over the parent's batches, using the digit tables to sum their histograms.
This costs $O(s)$ per batch. Initializing and closing all streams costs
$O(s)$ per nonempty parent, which we charge to its first batch.
The order within each batch is stable, and the order between batches
is preserved. Each child is therefore a stable subsequence of its parent.

\section{The algorithm and its cost}\label{sec:transfer}
At a strip boundary, the packed records contain no bits from the next
strip. We recover these bits by scanning the original permutation again.
This costs linear time per strip and avoids carrying a full rank or an
input position through the packed partitions.

\begin{center}
\begin{minipage}{.99\linewidth}
\hrule\smallskip
\textbf{Algorithm 1}\quad Exact inversion counting
\smallskip\hrule
\begin{enumerate}
\item Construct $\pi$, choose $h$ by~\eqref{eq:balance}, set the remaining
parameters by~\eqref{eq:shape}, and build the tables.
\item Initialize $I$ to the sum of the remainder inversion counts within
quotient classes, as in Section~\ref{sec:full}.
\item For each strip of the quotient, from most to least significant,
perform the following steps.
\begin{enumerate}[label=(\alph*)]
\item Scan $\pi$ in input order. Group records stably by the quotient
prefix preceding the strip. Store only the current $L$ bits of each
record in the packed sequences.
\item For each of the $t$ digits in the strip, from most to least
significant, add~\eqref{eq:cross} to $I$ for each nonempty parent.
Apply~\eqref{eq:route} to each batch and append the resulting intervals
to form the children.
\end{enumerate}
\item Return $I$.
\end{enumerate}
\hrule
\end{minipage}
\end{center}

\begin{lemma}\label{lem:correct}
Algorithm~1 returns $\Inv(A)$.
\end{lemma}
\begin{proof}
At the start of each strip, the scan places records with the same
earlier prefix in the same parent, in input order.
Section~\ref{sec:output} preserves this invariant at each digit.
A pair with equal quotients is tested only by its remainders in step~2.
For a pair with distinct quotients, consider their first differing
digit. The records still belong to the same parent in their original
order, and the comparison of their digits agrees with the comparison of
their ranks. Exactly one term in~\eqref{eq:cross} tests the pair.
Every longer prefix separates the records, even when a new scan
reconstructs the parents. This accounts for every pair exactly once.
Stable ranking and padding preserve the inversion count.
\end{proof}

\begin{proposition}[Cost of transposition and counting]\label{prop:transfer}
Suppose $P$ takes $O(sF(K,h))$ time and $O(n)$ reusable words after
$o(n)$ preprocessing time and space, where $F(K,h)\ge 1$.
Then Algorithm~1 uses $O(n)$ words and has worst-case running time
\begin{equation}\label{eq:trade}
   O\!\left(n\left(s^2+\frac{K}{s^2h}\,F(K,h)\right)\right).
\end{equation}
\end{proposition}
\begin{proof}
By~\eqref{eq:fit}, $L=\Theta(K/B)$, so $p=\Theta(B)$ and
$pt=\Theta(K/h)$. The realized prefixes form an initial interval of
nonnegative integers, since all quotients in $[N/M]$ occur and all
padding bits are zero. Thus we can use a direct-address directory of
at most $N/M$ entries. Counting sort, a scan, and packing cost $O(N)$
per strip. Across all strips this gives $O(nB)$.

Each digit level has exactly $N/M$ batches. Sections~\ref{sec:tables}--%
\ref{sec:output} bound the time outside the two transpositions by $O(s)$
per batch. The total time at all digit levels is therefore
\[
  O\!\left(pt\cdot\frac{N}{M}\cdot s F(K,h)\right)
  =O\!\left(\frac{nK}{Bh} F(K,h)\right).
\]
Adding $O(n)$ for preprocessing, ranks, padding, and remainders, and
using $B=s^2$, proves~\eqref{eq:trade}.

We store $\pi$, the prefix directory, and two consecutive levels.
Each level contains $N/B$ logical words of packed data.
There are at most $N/M$ nonempty parents, each with at most $s$
output streams, so the stream descriptors use $O(sN/M)=O(N/B)$ words.
The tables and the workspace for one transposition fit in $O(n)$
words and are reused.
\end{proof}

\section{Uniform transposition and the time bound}\label{sec:tapes}
Let $\TT(V;s,b)$ be the worst-case time of a fixed deterministic
multitape Turing machine for transposing an $s\times s$ matrix with
$b$-bit entries, where $V=s^2b$. Both matrices are stored in row-major
order, and each entry retains its internal bit order. For $P$ we have
$b=sL$, so each row occupies one logical word of $BL$ bits.

\begin{lemma}[Simulation in blocks of steps]\label{lem:simulation}
For a fixed machine as above, a table constructed in
$2^{K/4}\poly(K)$ time and space allows one transposition in
\begin{equation}\label{eq:simulation}
  O\!\left(s+\frac{\TT(V;s,sL)}{K}\right)
\end{equation}
word-RAM operations, with the same asymptotic bound on the number
of temporary words.
\end{lemma}
\begin{proof}
Let the machine have $d$ tapes, one head per tape, and an alphabet
encoded by $a$ bits per cell. Put $r=\lfloor cK\rfloor$ for a positive
constant $c$ depending only on the machine. At the start of each
simulation step take the window of $2r+1$ cells centered at each head.
A head moves at most one cell per transition, so these windows and the
current state determine the next $r$ transitions. No cell outside the
windows changes.

Choose $c$ small enough that the $d$ windows and the state require
$da(2r+1)+O(1)\le K/4$ bits. For each such index simulate $r$
transitions explicitly, leaving a halted configuration fixed.
Store the final state, the head displacements, and the updated windows.
Each entry occupies a constant number of words. Invalid indices may
have arbitrary entries.

Store each tape in consecutive blocks of $r$ cells, with neighboring
blocks linked and blank blocks added at either end as needed.
A head and its offset identify a window in a constant number of blocks.
Shifts and masks extract and replace these windows in constant time.
The displacement also changes the block pointer by at most a constant
number of links. Initialization and output cost $O(1+V/K)=O(s)$,
including the binary size parameters. If tape symbols need a different
encoding, tables on chunks of at most $c'K$ bits for a sufficiently
small fixed $c'>0$ perform the conversion within the same bounds.
There are at most $\lceil\TT(V;s,sL)/r\rceil$ simulation steps, each
requiring constant time and allocating at most a constant number of
new blocks.
\end{proof}

\topic{Transposition via integer multiplication.}
Let $\MM(m)$ denote the worst-case time of a fixed multitape machine
for computing the full product of two $m$-bit integers.
Harvey and van der Hoeven~\cite[Corollary~6.2]{HV} construct from
such a multiplier a transposition machine for matrices with arbitrary
entry widths. With their volume parameter set to $V$, both dimensions
equal to $s$, and entry width $sL$, their estimate is
\begin{equation}\label{eq:hv}
 \TT(V;s,sL)=O\!\left(\MM(V)+V\log(2+h)\right).
\end{equation}
Indeed, the additive term in their bound is
$O(V\log\log s)$ for large $s$, and $\log s=h$. Their reduction
permits arbitrary entry widths, so each block of $s$ records is
transposed intact.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the deterministic multitape multiplier of~\cite[Theorem~1.1]{OAI}
and the associated transposition machine of~\eqref{eq:hv}.
The same multiplier satisfies
$\MM(m)=O_\eta(m(1+\log m)^{1/2+\eta})$ for every fixed $\eta>0$.
Since $V=\Theta(sK)$, we have $\log V=\log K+h+O(1)=\Theta(h)$.
Equation~\eqref{eq:hv} and Lemma~\ref{lem:simulation} bound the cost
of one application of $P$ by
\begin{equation}\label{eq:trans}
  O_\eta\!\left(s+\frac{V h^{1/2+\eta}}{K}\right)
   =O_\eta\!\left(s h^{1/2+\eta}\right).
\end{equation}
The simulation table costs $2^{K/4}\poly(K)=o(n)$ time and space
to construct. The temporary storage for one call is $\poly(K)=o(n)$
words. Thus Proposition~\ref{prop:transfer} applies with
$F(K,h)=O_\eta(h^{1/2+\eta})$.

To see why the choice of $h$ in~\eqref{eq:balance} works, first
balance $s^2$ against $K/(s^2\sqrt{h})$, leaving the factor $h^\eta$
for the final estimate. This gives $s^4\asymp K/\sqrt{h}$.
By~\eqref{eq:width}, the chosen parameters satisfy this relation and give
\[
    s^2=\Theta\!\left(\frac{\sqrt K}{H^{1/4}}\right),\qquad
    \frac{K}{s^2h}F(K,h)
    =O_\eta\!\left(\frac{K}{\sqrt K/H^{1/4}}H^{-1/2+\eta}\right)
    =O_\eta\!\left(\frac{\sqrt K}{H^{1/4-\eta}}\right).
\]
Substituting $K=\Theta(\log n)$ and $H=\Theta(\log\log n)$
proves~\eqref{eq:strong}. Lemma~\ref{lem:correct} gives correctness,
and Proposition~\ref{prop:transfer} gives the linear space bound.

The simulation table depends only on the fixed machine and $K$.
The other tables and the digit width depend only on the input length.
Thus the same program satisfies~\eqref{eq:strong} for every fixed
$\eta>0$. In particular, taking $\eta=1/8$ gives
$T(n)/(n\sqrt{\log n})=O((\log\log n)^{-1/8})\to0$.
\end{proof}

\newpage
\section{Dominance counting and scope}\label{sec:scope}
\begin{corollary}\label{cor:dominance}
Given $n$ red or blue points in the plane with one-word integer
coordinates, the number of pairs $(r,b)$ with $r$ red, $b$ blue,
$x_r\le x_b$, and $y_r\le y_b$ can be computed within the time and
space bounds of Theorem~\ref{thm:main}.
\end{corollary}
\begin{proof}
Sort by increasing $x$, putting red before blue at equality.
Assign distinct ranks in order of decreasing $y$, assigning smaller
ranks to blue points at equality. Use input indices to break any
remaining ties. A desired pair is exactly an inversion whose earlier
point is red and whose later point is blue.

Carry one color bit with each record. In~\eqref{eq:cross} use earlier
red frequencies and current blue frequencies for cross-batch pairs.
The internal count and the remainder table use the same color restriction.
For writing the children, retain the histogram of both colors combined.
Padding contributes no inversions. Replacing $L$ by $L+1$ in the
record storage adds $B=o(K)$ bits per logical word and $M=o(K)$ color
bits per batch. The remainder table likewise gains $M$ bits per index.
The transposition entry width becomes $s(L+1)$, and the batch length
in bits remains $\Theta(sK)$. Both the table bounds and~\eqref{eq:trans}
therefore continue to hold.
\end{proof}

\topic{Scope of the bound.}
The corollary gives one total count. The method does not retain a
separate count for each blue point. The form of~\eqref{eq:trade}
also limits the exponent saving it can establish.
Even with $F=1$, the arithmetic--geometric mean inequality gives
\[
   s^2+\frac{K}{s^2h}\ \ge\ 2\sqrt{K/h}.
\]
For $h=\Theta(\log K)$ this expression is at least of order
$\sqrt{K/\log K}$. Thus optimizing~\eqref{eq:trade} alone cannot
yield an exponent below $1/2$ on $\log n$. This is a limitation of the
estimate and gives no lower bound for inversion counting.

\topic{Use of generative AI.}
ChatGPT (OpenAI) assisted with the exposition, proof development,
reference checks, and preparation of the \LaTeX{} source.

\end{document}